\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{tikz}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Undecidable canonical dimension in a fixed family}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Undecidable Canonical Dimension in a Fixed Smooth Projective Family},
  pdfkeywords={canonical dimension, rational maps, incompressibility, Diophantine sets, index}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txsyb/Z}{2124}
  \pdfglyphtounicode{tfm:txsyb/N}{2115}
  \pdfglyphtounicode{tfm:txsyb/R}{211D}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\cdim}{\operatorname{cdim}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\SB}{\operatorname{SB}}
\newcommand{\mX}{\mathcal X}
\newcommand{\mW}{\mathcal W}
\newcommand{\mA}{\mathcal A}
\newcommand{\mY}{\mathcal Y}
\newcommand{\mH}{\mathcal H}
\newcommand{\N}{\mathbb N}
\newcommand{\bb}{\boldsymbol}
\newcommand{\rat}{\dashrightarrow}
\begin{document}
\title{Undecidable Canonical Dimension\\in a Fixed Smooth Projective Family}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For \(a\ge1\) and \(n\ge a+16\) we construct a smooth projective family of geometrically integral \(n\)-folds over an open of the affine line over \(\Q\). At rational parameters the canonical dimension is either \(a\) or \(n\). Every computably enumerable subset of \(\Q\) is the inverse image of the first case under a cubic polynomial in \(\Z[x]\). For a fixed target set this degree is optimal even among rational functions defined on \(\Q\). All these fibers have index three and agree on point existence over every algebraic extension of \(\Q\) and every extension of any completion. After arbitrary base change their indices, canonical \(p\)-dimensions and restriction kernels in finite-coefficient Galois cohomology still agree. Two auxiliary fields jointly exclude all proper images of rational self-maps in the large case. A refinement prescribes point existence over \(\Q(B\times X)\) for a fixed base \(B\) and bounded products \(X\) of generalized Severi--Brauer varieties with real points and algebra degrees prime to three.
\end{abstract}



\section{How small can the image of a self-map be?}

Let \(Y\) be smooth, projective and geometrically integral over a field \(k\). Its canonical dimension is
\[
  \cdim Y=\min_{f:Y\rat Y}\dim\overline{f(Y)},
\]
where the maps are rational over \(k\). Thus \(Y\) is \emph{incompressible} if every such map is dominant. We ask whether one can decide incompressibility when the only input is a rational number specifying a fiber of a fixed smooth projective family over \(\Q\).

For example, we construct a family of \(17\)-folds with a map to one fixed plane cubic \(T\). Each rational parameter gives one of two outcomes. Either the map has a rational section, so that the fiber compresses to a curve, or the fiber cannot even be compressed to a divisor. There is no algorithm for distinguishing the two outcomes. In both cases the fiber has exactly the same point-existence answers as \(T\) over all number fields.

For an extension \(K/k\) put \(P_Y(K)=[Y(K)\ne\varnothing]\). Write \(d(Y)\) for the least dimension of a finite-type \(k\)-scheme with the same point-existence answers on \emph{all} extensions of \(k\). Lemma~\ref{l:min} recalls why \(d(Y)=\cdim Y\). The index \(\ind Y\) is the gcd of the degrees of its closed points. For a prime \(p\), \(\cdim_p Y\) is the minimum dimension of a closed subvariety of \(Y\) carrying a zero-cycle of degree prime to \(p\) over \(k(Y)\) \cite{KarpenkoICM,KR}. A computably enumerable (c.e.) set is a set that a program can enumerate. Rationals are coded by reduced fractions and completeness is under computable many-one reductions.

\Needspace{11\baselineskip}
\begin{theorem}[Two positive dimensions in one family]\label{t:main}
For each \(a\ge1\) there is a product \(B/\Q\) of \(a\) smooth plane cubics with the following property. For each \(n\ge a+16\) there are a nonempty open \(U\subseteq\A^1_{\Q}\), a smooth projective family \(\mY\to U\) of geometrically integral \(n\)-folds and a morphism \(\mY\to B\). Write \(Y_s\) for the fiber at \(s\in U(\Q)\).
\begin{enumerate}
\item Precisely one row of the following table holds for each \(s\).
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
Y_s\to B\text{ has a rational section}&Y_s(\Q(B))\ne\varnothing& d(Y_s)=\cdim Y_s\\
\midrule
\text{yes}&\text{yes}& a\\
\text{no}&\text{no}& n
\end{array}
\]
In the first row \(P_{Y_s}=P_B\) on all extensions of \(\Q\).
\item For every c.e.\ set \(S\subseteq\Q\) there is a cubic polynomial \(\lambda\in\Z[x]\) with \(\lambda(\Q)\subseteq U(\Q)\) such that
\begin{equation}\label{eq:gap}
 \boxed{\displaystyle \cdim Y_{\lambda(x)}=
 \begin{cases}a & x\in S,\\ n & x\notin S\end{cases}
 \qquad (x\in\Q).}
\end{equation}
No fixed target subset of \(\Q\) admits all c.e.\ sets as inverse images under rational functions of degree at most two defined on \(\Q\).
\item Every \(Y_s\) has index three. Its point predicate agrees with \(P_B\) on every algebraic extension of \(\Q\) and on every extension of every completion of \(\Q\).
\item For every extension \(K/\Q\), prime \(p\), finite discrete Galois module \(M\) over \(K\) and \(i\ge0\),
\begin{gather*}
 \ind (Y_s)_K=\ind B_K,\qquad \cdim_p (Y_s)_K=\cdim_p B_K,\\
 \ker[H^i(K,M)\to H^i(K(Y_s),M)]
 =\ker[H^i(K,M)\to H^i(K(B),M)].
\end{gather*}
Here \(K(Y_s)\) denotes the function field of \((Y_s)_K\), and likewise for \(B\).
\end{enumerate}
\end{theorem}

The proof gives the sufficient bound \(n-a\ge16\) and leaves the minimum gap open. The optimality assertion concerns only the degree of a change of parameter for one fixed target set. When \(a=1\) the common canonical \(3\)-dimension over \(\Q\) is one and all the other prime dimensions vanish. Indeed, \(T\) has a point of degree three and the residue fields of its closed points retain their degrees over the regular extension \(\Q(T)/\Q\). Part (iv) also gives agreement of the relative Brauer kernels by the Kummer sequence.

\begin{corollary}\label{c:dec}
For the fixed family, testing \(\cdim Y_s\le b\) for any fixed \(a\le b<n\) is c.e.-complete. The same holds for the existence of a nondominant rational self-map, of a rational map \(B\rat Y_s\), or of a rational section, and for equality \(P_{Y_s}=P_B\). Incompressibility is co-c.e.-complete. There is no algorithm approximating positive canonical dimension within any fixed multiplicative factor, even on smooth projective geometrically integral varieties over \(\Q\) with the data in \textup{(iii)} and \textup{(iv)} fixed for one plane cubic.
\end{corollary}

\begin{corollary}[Existential sentences]\label{c:logic}
Let \(\varphi_s\) express the existence of a point of \(Y_s\) in the language of rings. Among equivalent existential sentences over \emph{all} characteristic-zero fields, the minimum number of existential quantifiers is \(\cdim Y_s+1\). In particular, deciding whether \(a+1\) quantifiers suffice is c.e.-complete even in this fixed family.
\end{corollary}
\begin{proof}
We prove directly the sentence case of the relation between existential rank and essential dimension of Daans, Dittmann and Fehm \cite[Theorem~4.16, Example~4.18 and \S6]{DDF}. Quantifier-free sentences cannot separate \(\Q\) and \(\Q(Y_s)\), whereas \(\varphi_s\) does. An existential sentence with \(m\ge1\) quantifiers in prenex form describes a constructible subset of \(\A^m_\Q\) whose nonemptiness on field-valued points it tests. Here the subset has no rational point, since \(\ind Y_s=3\). If it were dense it would contain a nonempty open and hence a rational point. The disjoint union of its locally closed pieces therefore has dimension at most \(m-1\). So \(d(Y_s)\le m-1\).

Conversely, a reduced scheme of dimension \(d=d(Y_s)\) realizing the predicate can be stratified into finitely many pieces isomorphic to locally closed subsets of \(\A^{d+1}\). Indeed, on each integral component a separating transcendence basis and a primitive element give a birational hypersurface model. Pass to isomorphic dense opens and induct on the remaining dimension. Clear rational denominators. The disjunction of the resulting quantifier-free conditions uses one common block of \(d+1\) variables. Lemma~\ref{l:min} and Corollary~\ref{c:dec} finish the proof. Equivalence over \(\Q\) alone would give no such distinction, since all the sentences are false there.
\end{proof}

\subsection{Simultaneous point conditions}
We can prescribe which additional fields give a point. Fix bounds on the number of factors and the degrees of the central simple \(\Q\)-algebras in products
\[
 X=\prod_j\SB_{i_j}(A_j),\qquad 3\nmid\deg A_j,\qquad X(\R)\ne\varnothing .
\]
Here \(\SB_i(A)\) parametrizes right ideals of reduced dimension \(i\). Include \(1=\Spec\Q\), the empty product. Write \(\mX\) for this class, using rational multiplication tables as input. Put \(X\preceq X'\) if \(X(\Q(X'))\ne\varnothing\). This is a preorder by Lang--Nishimura. An upper set contains every \(X'\) above each member \(X\).

\Needspace{10\baselineskip}
\begin{theorem}[Simultaneous prescription]\label{t:sim}
For each such pair of bounds there is a constant \(c\) such that for \(a\ge1\) and \(n\ge a+c\) the family in Theorem~\ref{t:main} may be chosen to have the following additional property. For every c.e.\ relation \(\mA\subseteq\Q\times\mX\) whose rows are upper sets there is a cubic \(\lambda\in\Z[x]\) taking \(\Q\) into \(U(\Q)\) such that
\begin{equation}\label{eq:joint}
    Y_{\lambda(x)}\big(\Q(B\times X)\big)\ne\varnothing
       \quad\Longleftrightarrow\quad (x,X)\in\mA
       \qquad(x\in\Q,\ X\in\mX).
\end{equation}
For this same \(\lambda\), \eqref{eq:gap} holds with \(S=\{x:(x,1)\in\mA\}\).
\end{theorem}

With the coding in Section~\ref{sec:codes}, one may take \(c=16+2r+N\), where \(r\) counts rational code coordinates and \(\PP^N\) contains the coded products. The upper-set condition is necessary. If \(X\preceq X'\), the smooth variety \(B\times X\) has a point over \(\Q(B\times X')\). Apply Lang--Nishimura to a rational map from \(B\times X\) to the proper target. For computable \(\lambda\) the relation is c.e.\ by rational map search. Thus the theorem gives both directions of a classification.

\subsection{Relation to existing results}
The point-existence interpretation of canonical dimension is classical \cite{Merkurjev,KR,DDF}. We use the incompressibility of products of Severi--Brauer varieties due to Karpenko and Merkurjev \cite{KarpenkoMerkurjev} and the invariance of canonical \(p\)-dimension under \(p\)-equivalence \cite[Lemma~3.3]{KR}. The issue here is how far \emph{ordinary} canonical dimension can vary when these equivalences hold after every base change.

For smooth projective geometrically integral \(Y/k\), the condition \(\cdim Y=0\) is equivalent to \(Y(k)\ne\varnothing\) since \(k\) is relatively algebraically closed in \(k(Y)\). Poonen \cite[Theorem~1.1]{PoonenFamily} compares the decision problems for arbitrary and smooth projective varieties. Bhargava and Burungale \cite[Corollary~1.2(5)]{BB} state undecidability of the rational point problem for smooth projective geometrically integral varieties over \(\Q\). Here every fiber at a rational parameter fails to have a rational point. The two alternatives concern positive dimensions.

Poonen \cite[\S12.1]{Sampler} explains how the Kim--Roush theorem gives undecidability of rational sections for varying maps to the complex affine plane. Moret-Bailly \cite[Theorem~11.2]{MB} interprets integers in formally real function fields with parameters. We use Sun's integer representation theorem \cite{Sun}. Our projective test must work for \emph{every} map to the base cubic. Vanishing on a whole real fiber controls the possible integer multiples, while one cubic point suffices to specialize the remaining equations.

Several recent preprints concern related decisions. Ganz reports results on global quotients, isomorphism within a birational class and degrees of dominant maps between locally birational varieties \cite{GanzQuot,GanzIso,GanzDom}. Barez studies birational equivalence and rationality over \(\mathbb C\) with algebraic parameters \cite{Barez,BarezFano}. Over an algebraically closed field canonical dimension is zero. Our rational self-maps are defined over \(\Q\), and the parameter itself is rational. Our proofs use none of the results reported in these preprints or in \cite{BB}.

\subsection{Proof strategy}
A disjoint union would let us offer several alternative ways to obtain a point. Geometric integrality rules out that construction. Instead we place the alternatives above different rational points, called marks, of a single elliptic curve. A conic and the orders of three rational functions force the condition at each mark.

We fix a single enumeration of pairs \((s,X)\). The products \(X\) listed at \(s\) determine which points are available on the fiber. If one listed product has a rational point, we obtain a section. A section gives the small value. The difficult direction is to deduce incompressibility in its absence. We use two fields \(F,F_*\) over which points exist, but in the absence of a section they must map to disjoint subsets of an elliptic curve. The field \(F\) forces any image of dimension at most \(n-1\) to lie over just one subset. The field \(F_*\) then rules it out. Figure~\ref{fig:logic} shows the two roles of the arithmetic test. We build the fields in Section~\ref{sec:fields}, encode the arithmetic in Sections~\ref{sec:codes}--\ref{sec:integer}, and construct the family in Section~\ref{sec:geometry}. Section~\ref{sec:end} combines the two arguments.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth,
  nb/.style={draw=black!55,fill=black!2,rounded corners=1.3pt,align=center,inner sep=5pt},
  ar/.style={->,semithick,black!75}]
\node[nb,text width=48mm] (s) at (0,0) {Does the list at \(s\) contain a product with a rational point?};
\node[nb,text width=53mm] (y) at (-3.58,-1.55) {A witness over \(\Q(T)\) gives a section over \(B\).};
\node[nb,text width=61mm] (n) at (3.58,-1.55) {Over \(F\) and \(F_*\), points must lie above disjoint sets of marks.};
\node[nb,text width=53mm] (ys) at (-3.58,-3.04) {\(B\) is incompressible.\\ \(\cdim Y_s=a\)};
\node[nb,text width=61mm] (ns) at (3.58,-3.04) {No proper image passes both tests.\\ \(\cdim Y_s=n\)};
\draw[ar] (s.west) -| node[pos=.28,above]{yes} (y.north);
\draw[ar] (s.east) -| node[pos=.28,above]{no} (n.north);
\draw[ar] (y)--(ys);
\draw[ar] (n)--(ns);
\end{tikzpicture}
\caption{How point existence on a listed product determines the dimension.}\label{fig:logic}
\end{figure}

\section{Images, sections and zero-cycles}

We work in characteristic zero. We use Lang--Nishimura in the following form \cite{Poonen}. A rational map from a smooth integral variety to a proper variety transfers existence of a point over the ground field. The source may be open, and the point need not be in the domain of the map. This last feature will be important when we cut down the dimension.

For the point predicate, the following is the smooth proper case of the dimension characterization in \cite[Lemmas~6.8, 6.10 and Corollary~6.23]{DDF}. We give the short proof to allow arbitrary finite-type schemes as competitors.

\begin{lemma}\label{l:min}
For a smooth projective geometrically integral \(Y/k\), \(d(Y)=\cdim Y\).
\end{lemma}
\begin{proof}
The reduced image closure of a rational self-map has the same point predicate by Lang--Nishimura and inclusion. Conversely let \(Z\) be any finite-type scheme with that predicate. A point of \(Z\) over \(k(Y)\) gives a residue field \(L\subseteq k(Y)\) of transcendence degree at most \(\dim Z\). Then \(Y(L)\ne\varnothing\). Extending such a point to \(k(Y)\) gives a self-map with image dimension at most \(\dim Z\).
\end{proof}

\begin{lemma}[Excluding a divisor]\label{lem:two}
Let \(Y/k\) be a smooth projective integral \(n\)-fold with a morphism \(\pi:Y\to E\). Assume \(Y\) has points over fields \(F,F_*\) extending \(k\). Suppose all \(F\)-points project into a closed subset \(D_0\subset E\) and all \(F_*\)-points into a disjoint closed subset \(D_*\). If
\[
 k\subseteq L\subseteq F,\quad Y(L)\ne\varnothing
       \quad\Longrightarrow\quad \trdeg_k L\ge n-1 ,
\]
then \(Y\) is incompressible.
\end{lemma}
\begin{proof}
Let \(Z\) be the reduced image closure of a rational self-map. Lang--Nishimura gives points on \(Z\) over both fields. If \(\dim Z\le n-1\), the image of any \(\Spec F\to Z\) has residue field of transcendence degree at least \(n-1\), so it is the generic point of the integral variety \(Z\). Consequently \(Z\subseteq\pi^{-1}(D_0)\), contradicting the second point.
\end{proof}

\begin{lemma}[Two coprime extensions]\label{l:invariants}
Let \(Y\to B\) be a dominant morphism of smooth projective geometrically integral varieties over \(k\) with smooth geometrically integral generic fiber. If the morphism admits rational sections after two finite extensions of coprime degrees, the equalities in Theorem~\ref{t:main}\textup{(iv)} hold after every extension of \(k\).
\end{lemma}
\begin{proof}
Work over any such extension \(K\). The projection implies \(\ind B_K\mid\ind Y_K\). Over the residue field of each closed point of \(B_K\), base change each of the two constant extensions. On every field factor of the resulting finite \'etale algebra, Lang--Nishimura applied to the corresponding section gives a point of \(Y\). Summing and pushing down gives two cycles of degrees the degree of the closed point times the two coprime integers. This proves the opposite divisibility.

Put \(L=K(B)\) and let \(V/L\) be the generic fiber. The sections give a zero-cycle of degree one on \(V\). Thus for every \(p\) there are correspondences of multiplicity prime to \(p\) in both directions between \(B_K\) and \(Y_K\), by the projection and the closures of points of \(V\) with their coefficients. The canonical \(p\)-dimensions agree by \(p\)-equivalence \cite[Lemma~3.3]{KR}.

Finally \(H^i(L,M)\to H^i(L(V),M)\) is injective. For a closed point of \(V\) with residue field \(L'\), smoothness embeds \(L(V)\) into an iterated Laurent series field over \(L'\) by completing in regular parameters. The coefficient field can be chosen over \(L\) by separability. Restriction from a characteristic-zero field \(D\) to \(D((t))\) is injective in Galois cohomology. The map of absolute Galois groups has a section acting on coefficients and fixing compatible roots of \(t\), by unramified extension and tame ramification \cite{SerreLocalFields}. A class killed by \(L(V)\) therefore vanishes over every \(L'\). Corestriction and the gcd of the degrees finish the proof, since \(K(Y)=L(V)\).
\end{proof}

\section{Two fields that force different images}\label{sec:fields}
We construct \(B\), a product \(R\) of dimension \(n-a-1\) and a Severi--Brauer surface \(P_*\). The two field extensions will be the function fields of \(B\times R\) and \(B\times P_*\). We want the surface to split whenever \(B\) has a point over a number field, yet to remain nonsplit over the first function field. Write \(H_D=\ker[\Br(\Q)\to\Br(\Q(D))]\). We use the local invariant sequence for number fields, equality of period and index there, and the Brauer kernel of a Severi--Brauer variety \cite{Neukirch,GilleSzamuely}.

\subsection{The common base}
Set $\Delta=\{5,17\}$, $w=13$ and $b=5\cdot13\cdot17=1105$. Consider
\[
 T_1:\ X^3+bY^3+b^2Z^3=0,\qquad
 T_i:\ X^3+bY^3+\gamma_iZ^3=0\quad(2\leq i\leq a+1).
\]
Here $\gamma_i=w^2 r_i$, where the $r_i$ are distinct primes not dividing $3\cdot109 b$ chosen so that $\gamma_i\equiv1\bmod p$ for all $p\in\Delta$, by Dirichlet's theorem. Write $T=T_1$. Set $B=\prod_{i=1}^a T_i$ and $B_\epsilon=B\times T_{a+1}^{\epsilon}$ for $\epsilon=0,1$, omitting a factor with exponent zero. Each curve has the point $[-\sqrt[3]b:1:0]$ over $L_0=\Q(\sqrt[3]b)$. At $w$ the three terms in each equation have distinct valuations modulo three whenever the ramification index is prime to three, ignoring zero terms. Thus a point requires ramification index divisible by three. In particular both products have index three. At every $p\in\Delta$ the same obstruction holds for $T_1$, while $T_i$ for $i>1$ has a local point by Hensel's lemma with $Y=0$.

The Jacobian of \(T\) is the Jacobian of the Fermat cubic, with model
\[
 J:\ y^2=x^3-432,\qquad J(\Q)\simeq\Z/3.
\]
Indeed, scaling the last two coordinates by \(\sqrt[3]b\) and its square identifies the cubics geometrically. The descent discrepancy is \(\operatorname{diag}(1,\zeta,\zeta^2)\), \(\zeta^3=1\). It fixes the residue differential, so its action on the Jacobian is trivial in characteristic zero. On \(u^3+v^3=1\) one uses \(x=12/(u+v),\ y=36(u-v)/(u+v)\). The three rational points are the coordinate solutions by Fermat's theorem for exponent three \cite{Fermat}.

\begin{lemma}\label{lem:base}
The products $B_\epsilon$ are incompressible. The class $\beta\in\Br(\Q)$ with invariants $1/3$ at $17$, $-1/3$ at $5$ and zero elsewhere lies outside $H_{B_1}$. Let $P_*$ be its Severi--Brauer surface. If $K$ is a number field or an extension of a completion of $\Q$ and $B(K)\ne\varnothing$, then $P_*(K)\ne\varnothing$.
\end{lemma}
\begin{proof}
The Jacobians $J_i$ of the $T_i$ are pairwise nonisogenous over $\Q$. At $r_i$ for $i>1$ all other curves have good reduction. For $T_i$, identify it with the Fermat cubic by scaling $Y,Z$ by cube roots of $b,\gamma_i$. Over the maximal unramified extension at $r_i$ the first scale is available and an inertia element multiplies the second by a primitive cube root. The resulting diagonal automorphism acts nontrivially on the residue differential, hence nontrivially on the Jacobian. It acts nontrivially on a prime-to-$r_i$ Tate module, since the action of endomorphisms there is faithful. The untwisted Fermat cubic has good reduction at $r_i$, so the good reduction criterion proves the assertion \cite{ST,Silverman}.

Over an algebraic closure, a rational map between products of these torsors extends and is a translation of a homomorphism, by the extension and rigidity theorems for abelian varieties \cite{MilneAbelian}. The homomorphism part of a rational map over $\Q$ is defined over $\Q$, since changing the origins changes only translations. In a self-map each target factor therefore receives a map only from its matching source factor. A constant component would give a rational point, excluded at $w$. All components are dominant on their own factors. This proves incompressibility. Adjoining geometrically rational factors to the source does not change the maps to any of these curves, by restriction to lines after base change and descent.

Write \(B_1=T\times B'_1\), \(L=\Q(B'_1)\). We claim that
\[
 H_{B_1}=H_T+H_{B'_1}.
\]
Indeed \(T(L)=\varnothing\) and \(J(L)=J(\Q)\) by the same factorization argument. The invariant geometric Picard classes of \(T_L\) have degrees exactly \(3\Z\). The hyperplane class has degree three, and a degree-one class would give a point of \(\operatorname{Pic}^1_{T_L/L}\simeq T_L\). Thus they are generated by the hyperplane class and \(J(\Q)\). The Picard--Brauer sequence, using injectivity of the Brauer group of a smooth curve into that of its function field \cite{Poonen,GilleSzamuely}, identifies the kernel over \(L\) with the obstruction image of these classes. By functoriality it is the restriction of \(H_T\). Taking its preimage in \(\Br(\Q)\) proves the claim.

All classes in \(H_{B'_1}\) vanish at \(17\) by local solubility. To see the same for \(H_T\), the hyperplane class already descends, and \(J(\Q)\) is generated by \((12,36)\). In the good reduction at \(17\) the chord and tangent law gives
\[
       [2](5,4)=(16,14),\qquad [3](5,4)=(12,2)\equiv(12,36).
\]
Since multiplication by three is \'etale over \(\Z_{17}\), the generator is divisible by three in \(J(\Q_{17})\). The local obstruction image is killed by three, by restriction to the cubic field obtained by adjoining \(\sqrt[3]b\) and corestriction. Hence the obstruction of the generator vanishes at \(17\). This proves \(\beta\notin H_{B_1}\).

The global invariant sequence gives the specified class \(\beta\), of index three by period--index equality. Over a number field carrying a \(T\)-point, every local degree above \(5\) and \(17\) is divisible by three by the valuation argument. Thus all invariants of the restricted class vanish.

For arbitrary extensions of completions, only $p\in\Delta$ needs attention. Here one uses the full local kernel, which can be larger than the restriction of the global kernel. The local index of $T_1$ there is exactly three by the valuation argument and the cubic point. By the Roquette--Lichtenbaum theorem \cite[Th.~3]{Lichtenbaum}, the kernel of $\operatorname{Br}(\Q_p)\to\operatorname{Br}((T_1)_{\Q_p})$ has order three. Since $\operatorname{Br}(\Q_p)\simeq\Q/\Z$, this kills the restriction of $\beta$. Pull back along any point of $T_1$ over the given extension.
\end{proof}

\subsection{The dimension forced by the first field}
For the dimension of $R$ write $d=n-a-1=2m+\epsilon$, with $\epsilon=0,1$ and $m\geq1$. Choose $m$ disjoint pairs of finite primes outside $3b\prod_{i>1}\gamma_i$. Let $\alpha_j$ have invariants $1/3,-1/3$ on pair $j$ and zero elsewhere. With $\operatorname{SB}$ denoting the Severi--Brauer variety of the division representative, put
\[
 P_\alpha=\prod_{j=1}^m\operatorname{SB}(\alpha_j),\quad
 R=P_\alpha\times T_{a+1}^{\epsilon},\quad
 F=\Q(B\times R),\qquad F_*=\Q(B\times P_*).
\]

\begin{lemma}\label{lem:fields}
The fields $F,F_*$ are regular over $\Q$ and formally real. The two defining products each have a point over a number field of degree a power of three. Moreover
\[
 P_*(F)=R(F_*)=\varnothing,\qquad H_{B\times R}\cap H_{B\times P_*}=H_B .
\]
If $\Q\subseteq K\subseteq F$ and $B(K),R(K)$ are both nonempty, then $\operatorname{trdeg}_{\Q}K\geq a+d$.
\end{lemma}
\begin{proof}
All varieties are geometrically integral. Over $L_0$ the curves and $P_*$ have points. A single cubic extension of $L_0$ splits all the $\alpha_j$ by imposing local degree three at every place above the chosen pairs, using simultaneous Eisenstein conditions. This gives a point over an extension of degree nine. Each defining product thus has a smooth real point, so both function fields are formally real.

At the chosen pairs $B_1$ has local points by the finite-field bound for genus-one curves and smooth lifting. Thus $H_{B_1}$ has zero invariants there. Successive application of Amitsur's theorem \cite[Th.~5.4.1]{GilleSzamuely} gives
\[
 H_{B\times R}=H_{B_\epsilon}+\langle\alpha_1,\ldots,\alpha_m\rangle,
 \qquad H_{B\times P_*}=H_B+\langle\beta\rangle .
\]
The disjoint supports detect every $\alpha_j$ coefficient. Lemma~\ref{lem:base} detects the remaining $\beta$ coefficient modulo $H_{B_1}$. This gives both exclusions and the intersection formula.

Put $F_0=\Q(B_\epsilon)$ with its specified embedding in $F$. A $B_\epsilon$-point over $K$ gives a rational map $B_\epsilon\times P_\alpha\dashrightarrow B_\epsilon$ which factors through a dominant self-map of $B_\epsilon$ by the proof of Lemma~\ref{lem:base}. Hence $K$ contains a copy of $F_0$ inside $F_0$ over which $F_0$ is finite. It follows that $KF_0/K$ is algebraic. Over $F_0$ the $\alpha_j$ remain independent of index three. They form a minimal basis in the sense of \cite[\S2]{KarpenkoMerkurjev}, since every nonzero class in their span has index at least three. Thus $\cdim((P_\alpha)_{F_0})=2m$ by \cite[Corollary~2.8]{KarpenkoMerkurjev}. A $P_\alpha$-point over $KF_0\subseteq F_0(P_\alpha)$ therefore forces $\operatorname{trdeg}_{F_0} KF_0\geq2m$. Adding $a+\epsilon$ proves the claim.
\end{proof}

\begin{example}[The first dimension covered]\label{ex:17}
For \(a=1,\ n=17\) we have \(d=15,\ m=7,\ \epsilon=1\). Thus \(B=T\) and \(R\) is a product of seven Severi--Brauer surfaces and \(T_2\). The field \(F\) has transcendence degree \(16\), and no subfield of smaller transcendence degree carries points of both \(T\) and \(R\). This leaves a possible image of dimension \(16\). The field \(F_*\), of transcendence degree only three, will exclude that case.
\end{example}

\subsection{Maps to the cubic}
Write \(B_\epsilon=T\times B'_\epsilon\). All fields used to test the arithmetic will be of the form
\begin{equation}\label{eq:K}
 K=\Q(B_\epsilon\times V),\qquad V\text{ smooth geometrically rational with }V(\R)\ne\varnothing .
\end{equation}
These are regular over \(\Q\) and formally real, by expansion at a smooth real point. We allow \(V=1\). By the factorization above, \(p\in T(K)\) is a nonconstant self-map of \(T\) over \(\Q\) and any \(z\in J(K)\) is a map \(T\to J\) over \(\Q\). Such maps extend everywhere on \(T\).

Define \(\delta:T\to J\) by \(\delta(q)=[\OO_T(3q)\otimes\OO_T(-1)]\). In coordinates with the flex
\[
 q_0=[-\sqrt[3]b:1:0]\in T(L_0)
\]
as origin, this is multiplication by three. The real group \(J(\R)\) is connected because \(x^3-432\) has one real root. We use its circle group structure \cite{Silverman}.

\begin{lemma}[A common flex]\label{l:flex}
For every \(p\in T(K)\) the map \(D=\delta\circ p\) equals \([1+3j]\delta\) for some \(j\in\Z\). In particular \(D(q_0)=O_J\). If \(z\in J(K)\) vanishes at every real point of \(D^{-1}(O_J)\), then \(z=[v]D\) for a unique \(v\in\Z\).
\end{lemma}
\begin{proof}
An endomorphism of \(J\) over \(\Q\) acts on its rational tangent line by a rational algebraic integer, and this action is faithful. Thus the homomorphism part of any map \(T\to J\) over \(\Q\) is multiplication by an integer \(r\). If \(3\nmid r\), a linear combination of that map and \(\delta\) has linear part \(1\), giving a \(\Q\)-isomorphism \(T\simeq J\), contrary to \(T(\Q)=\varnothing\). Every such map therefore has the form \([j]\delta+A\), \(A\in J(\Q)\). Apply this to the torsor difference \(p-\operatorname{id}_T\). Since \(\delta\circ p=\delta+[3](p-\operatorname{id}_T)\) and \([3]A=0\), the first assertion follows.

In real coordinates based at \(q_0\), \(D\) is multiplication by \(b'=3(1+3j)\). Its real kernel is cyclic of order \(|b'|\). Vanishing of \(z\) there kills the translation part and forces its slope to be divisible by \(b'\). This proves the formula. Uniqueness follows from surjectivity of \(D\).
\end{proof}

\section{One enumeration and cubic changes of parameter}\label{sec:codes}

\begin{lemma}\label{l:cubic}
There is a computable sequence of cubic polynomials \(\lambda_j\in\Z[x]\) that are injective on \(\Q\) with pairwise disjoint rational images.
\end{lemma}
\begin{proof}
Take distinct primes \(p_j\equiv1\bmod 3\), \(j\ge1\). Choose a positive integer \(u_j\) by the Chinese remainder theorem with \(u_j\equiv p_j\bmod p_j^2\) and with \(-u_j\) a noncube unit modulo every \(p_i\) for \(i<j\). Set
\begin{equation}\label{eq:cubic}
       \lambda_j(x)=\left(\prod_{i<j}p_i^2\right)(x^3+u_j).
\end{equation}
At \(p_j\) the valuations of \(x^3\) and \(u_j\) are unequal, with the convention \(v_{p_j}(0)=+\infty\). Thus \(\lambda_j(x)\ne0\) and its valuation is \(0\) or \(1\) modulo three. For \(k>j\), a \(p_j\)-integral input \(y\) gives a unit \(y^3+u_k\), while a nonintegral input gives valuation \(3v_{p_j}(y)\). Hence \(v_{p_j}(\lambda_k(y))\equiv2\bmod3\). Injectivity follows from that of cubing on \(\Q\).
\end{proof}

\begin{proposition}[Optimal degree]\label{p:degree}
No \(D'\subseteq\Q\) has all c.e.\ sets as inverse images by rational functions over \(\Q\) of degree at most two defined at all rational numbers.
\end{proposition}
\begin{proof}
Such a \(D'\) must be undecidable since preimages under computable functions preserve decidability. Ask for a map whose preimage is the positive integers. A constant fails, and a linear fractional function without a rational pole on the affine line is an affine bijection, making \(D'\) decidable. For a degree-two function \(\lambda\), the quadratic extension \(\Q(x)/\Q(\lambda(x))\) gives a nonidentity M\"obius involution \(\iota\) over \(\Q\) with \(\lambda\circ\iota=\lambda\). All positive integers except possibly one must be sent by \(\iota\) to positive integers. A nonaffine \(\iota\) would give distinct integers tending to a finite limit. An affine involution of order two has slope \(-1\), also impossible.
\end{proof}

\subsection{The list at each parameter}
Use \(r\) rational coordinates \(\bb c=(c_1,\ldots,c_r)\) to code products in \(\mX\). Fix equations
\begin{equation}\label{eq:inc}
           G_\ell(\bb c,\xi)=0,\qquad \xi\in\PP^N,
             \qquad \deg_\xi G_\ell=d_\ell ,
\end{equation}
polynomial in \(\bb c\) and homogeneous in \(\xi\), describing each product at its valid codes. To do this, write the equations for subspaces stable under right multiplication by each basis vector in a Grassmannian, use Pl\"ucker and Segre embeddings, and embed the finitely many shapes in linear subspaces of one projective space. A tag in the code selects the shape by polynomial interpolation. Validity is effective. Associativity and a unit are algebraic tests, central simplicity can be checked by the isomorphism \(A\otimes A^{\rm op}\to\operatorname{End}_{\Q}(A)\), and the real condition by real quantifier elimination. For \(\mX=\{1\}\) take \(r=N=0\) and no equations.

Enumerate all programs listing pairs \((x,\bb c)\) of rational inputs and valid codes, filtering the outputs and repeating every program infinitely often. Dovetail their runs. A pair from program \(j\) enters a single c.e.\ set \(\mW\) as \((\lambda_j(x),\bb c)\). Denote the products listed at \(s\) by \(\mW_s\). This list is fixed before the construction of the family. A finite set of forbidden parameters meets only finitely many images in \eqref{eq:cubic}. Thus after the open \(U\) has been chosen, any program still has a copy whose whole rational image is admissible.

\begin{lemma}[Number of integer variables]\label{l:Sun}
There is a polynomial \(P(s,\bb c,\bb v)\) over \(\Q\), with \(h=11+r\) entries in \(\bb v\), such that for rational \(s,\bb c\)
\[
   (s,\bb c)\in\mW
      \quad\Longleftrightarrow\quad
       \exists\,\bb v\in\Z^h\quad P(s,\bb c,\bb v)=0,\quad v_h>0.
\]
If \(s\in\Q\) and \(\bb c\) is allowed in any formally real extension, the right side still forces \(\bb c\in\Q^r\) and membership in the list.
\end{lemma}
\begin{proof}
Use \(r+2\) integers \(b_0,\ldots,b_r,q\), where \(q\ne0\) is a single denominator and \(b_0=qs,\ b_j=qc_j\) for \(1\le j\le r\). Encode integer tuples injectively in \(\N=\{0,1,\dots\}\) by first applying \(u\mapsto2u^2+u\) and then iterating \((i,j)\mapsto(i+j)(i+j+1)+2j\). The first map is injective by subtraction and the second separates successive diagonals \(i+j=\mathrm{const}\). The codes of tuples with \(q\ne0\) and ratios in \(\mW\) form a c.e.\ subset of \(\N\).

By Sun \cite[Theorem~1.1(i), (1.2)--(1.3)]{Sun}, membership of a nonnegative integer in this set is represented by one polynomial in the input and nine integer unknowns, with the last required to be positive. Indeed a nonnegative last unknown suffices for necessity, and successful instances have witnesses with arbitrarily large last unknown. Substitute the tuple code and add the square of the resulting polynomial to the sum of the squares of the equations identifying each ratio by cross multiplication. A zero forces each equation separately. The code test enforces \(q\ne0\) before we infer rationality. This uses \(r+2+9\) integers in total. This gives the asserted \(P\).
\end{proof}

\section{Reading integers on a plane cubic}\label{sec:integer}

Fix a rational parameter \(s\) and a field \(K=\Q(T\times B'_\epsilon\times V)\) as in \eqref{eq:K}. We need to handle an arbitrary \(p\in T(K)\), because a point on the final variety can project to any such \(p\). As before put \(D=\delta(p)\). The same letter denotes the corresponding map \(T\to J\). The test below uses two observations. Vanishing on the whole real zero fiber of \(D\) forces integral multiples. Expansion at the single flex \(q_0\) then recovers the integers and specializes the projective conditions.

\subsection{A bounded expression and a sign}

On \(J\) put
\[
 H(Z)=\frac{1}{1+x(Z)^2},\qquad U_1(Z)=\frac{y(Z)}{1+x(Z)^2}.
\]
These functions are regular at all formally real points, including \(O_J\), where their orders are four and one. Also \(U_1^4/H\) tends to \(1\) there, by \(y^2=x^3-432\). For a variable \(z\in J(K)\) define
\begin{equation}\label{eq:sign}
   \sigma(z,D)=\frac{U_1(z)U_1(D)^3}{H(z)+H(D)} .
\end{equation}
Its denominator is nonzero in \(K\), since \(D\) is nonconstant. At any real zero of \(D\), the expression is regular as a function of the source curve. If \(z\) does not vanish there, the denominator is a unit. Otherwise the denominator has order four, since the summands have nonnegative leading coefficients, \(D\) is unramified and the numerator has order at least four. In particular
\begin{equation}\label{eq:signlimit}
  \sigma([v]D,D)\big|_{D=O_J}=\frac{v}{1+v^4}\qquad(v\in\Z),
\end{equation}
by the action of multiplication on the tangent line. This also holds for \(v=0\).

To obtain a large rational constant use
\[
 J_0:\ Y^2=X^3+9X+1,\qquad M(W)=\frac{1}{(X(W)-1)^2}.
\]
The curve has discriminant \(-16\cdot27\cdot109\) and negative valuation of its \(j\)-invariant at \(109\). All \(T_i\) have good reduction there. Thus \(J_0(K)=J_0(\Q)\) by nonisogeny and the factorization in Section~\ref{sec:fields}. The function \(M\) is regular at all those points, taking value zero at the origin, since \(11\) is not a rational square. Its values are unbounded. Indeed the double of \((0,1)\) has \(X=81/4\), so Nagell--Lutz gives infinite order \cite{Silverman}. The multiples are dense in the connected real circle, which has points with \(X=1\).

\subsection{A four-square criterion}

Pourchet \cite{Pourchet} gives five squares for nonnegative polynomials over \(\Q\). Here we need only the following special case of the four-square criterion \cite[Ch.~17]{Rajwade}.

\begin{lemma}\label{l:four-squares}
Let \(u,v\in\Q(x)\) be regular on the real affine line. If \(u^2-2v^2\) is strictly positive there, it is a sum of four squares in \(\Q(x)\).
\end{lemma}
\begin{proof}
Write \(u=r a,\ v=r b\) with \(a,b\in\Q[x]\) coprime and \(r\in\Q(x)\). At each real argument at least one of \(a,b\) is nonzero, so \(r\) is regular and nonzero there. Thus \(a^2-2b^2\) is strictly positive. Its leading coefficient is a positive rational, hence a sum of four rational squares by Lagrange's theorem.

Let \(f\) be a monic irreducible factor. The field \(k_f=\Q[x]/(f)\) has no real place, and \(b\) is a unit modulo \(f\) by coprimality. Hence \(a/b\bmod f\) is a square root of two. Since \(t^2-2\) is Eisenstein at \(2\), every local degree above \(2\) is even. The Hamilton quaternion algebra \(\mathbb H=(-1,-1)_{\Q}\) has invariant \(1/2\) at \(2\) and at the real place, zero elsewhere. The local invariant formula and the global Brauer sequence therefore give \(\mathbb H\otimes k_f\simeq M_2(k_f)\) \cite{Neukirch,GilleSzamuely}.

For clarity, pull a nonzero proper right ideal of \(M_2(k_f)\) back to \(\mathbb H[x]\) under reduction modulo \(f\). As \(x\) is central and \(\mathbb H\) is a division ring, right ideals are principal by division with remainder. For a monic generator \(q\) we have \(f=qh\), with \(q,h\) both nonconstant since the ideal lies strictly between \((f)\) and the whole ring. Quaternion conjugation gives a multiplicative norm \(N(q)=q\bar q\), the sum of the four coordinate squares. The monic nonconstant polynomials \(N(q),N(h)\) have product \(f^2\), so both equal \(f\). Multiplying the representations, including the leading coefficient and \(r^2\), proves the lemma.
\end{proof}

\subsection{One equation for the list}

Take \(k\ge\max(1,\deg_{\bb v}P)\). Write \(P^{\rm h}\) for homogenization in that block to degree \(k\), with homogenizing variable first. For \(z_i\in J(K)\), \(\bb c\in K^r\), \(\xi\in\PP^N(K)\) put
\begin{align}
 L&=P^{\rm h}(s,\bb c,U_1(D),U_1(z_1),\ldots,U_1(z_h)),\notag\\
 \Psi&=\sum_{i=1}^h\frac{H(z_i)}{H(D)}+\frac{L^4}{H(D)^{k+1}}
    +\sum_\ell\frac{G_\ell(\bb c,\xi)^2}
         {H(D)(\sum_{j=0}^N\xi_j^2)^{d_\ell}} .\label{eq:psi}
\end{align}
Fix a positive integer \(e>\max\{2\deg_{\bb c}P,\max_\ell\deg_{\bb c}G_\ell\}\), ignoring absent blocks. With \(M=M(W)\), put
\[
   \Theta=M\sigma(z_h,D)+M^2H(D),\qquad
   \Lambda_s=1+\Big(\sum_{j=1}^r c_j^2\Big)^e+\Psi .
\]
Our test is the single equation
\begin{equation}\label{eq:test}
           \Theta^2=2\Lambda_s^2+\sum_{\nu=1}^4 w_\nu^2 .
\end{equation}
The factor two allows four squares. Connectedness will recover the sign lost in squaring.

\begin{proposition}\label{p:test}
If \eqref{eq:test} has a solution over \(K\) for some \(p\in T(K)\), then some product in \(\mW_s\) has a point over \(\Q(B'_\epsilon\times V)\). Conversely, if some product in \(\mW_s\) has a \(K\)-point, then \eqref{eq:test} has a solution for the natural projection \(p\), with \(\sum w_\nu^2\ne0\).
\end{proposition}
\begin{proof}
\hd{Integral slopes}
At any \(q\in T(\R)\) expand in a local parameter \(t\) with \(B'_\epsilon\times V\) generic. Order the formally real residue field \(\R(B'_\epsilon\times V)\) and take \(t\) positive infinitesimal. By \eqref{eq:sign} and constancy of \(M\), \(\Theta\in\Q(T)\) is regular at \(q\). All summands of \(\Lambda_s\) are nonnegative, so \(\Lambda_s\ge1\). A pole of any summand would force a pole of \(\Theta^2\) by \eqref{eq:test}. At each real zero of \(D\), regularity of \(H(z_i)/H(D)\) forces \(z_i\) to vanish. Lemma~\ref{l:flex} gives \(z_i=[v_i]D\) for integers \(v_i\).

\hd{Recovering the sign}
The inequality \(\Theta^2\ge2\) in each of these ordered fields implies \(\Theta(q)^2\ge2\) by taking residues. This uses no evaluation of the coordinates \(\xi\) or \(\bb c\) at \(q\). In particular \(M>0\). The circle map \(D:T(\R)\to J(\R)\) is surjective, so choose \(q\) above \((\sqrt[3]{432},0)\). Then \(\sigma=0\) and \(\Theta(q)=M^2H(D(q))>0\). By connectedness of \(T(\R)\simeq J(\R)\), the function \(\Theta\) is positive on all of \(T(\R)\). Evaluating at the real flex in \eqref{eq:signlimit} gives
\[
       M\,\frac{v_h}{1+v_h^4}>0,\qquad\text{so }v_h>0.
\]

\hd{Specializing at a cubic point}
Use the divisor defined by \(q_0\), with formally real residue field \(L_0(B'_\epsilon\times V)\). The same order argument applies. Leading squares cannot cancel, so every \(c_j\) is integral at the divisor. The term involving \(L\) forces \(\ord_{q_0} L\ge k+1\). Now \(U_1(D)\) has order one and \(U_1([v_i]D)/U_1(D)\) reduces to \(v_i\). Dividing \(L\) by \(U_1(D)^k\) and reducing yields
\[
             P(s,\overline{\bb c},\bb v)=0 .
\]
Lemma~\ref{l:Sun} shows that \(\overline{\bb c}\) is a rational code listed at \(s\).

Choose integral coordinates for \(\xi\) with one unit. Their sum of squares is a unit. The last sum of \eqref{eq:psi} forces each \(G_\ell\) to vanish to order at least two. Hence \(\overline{\xi}\) gives a point of the listed product over the residue field. This is a degree-three extension of \(\Q(B'_\epsilon\times V)\) by geometric integrality. For a central simple algebra, extension of degree three changes the index from \(i\) to \(i'\) with \(i'\mid i\mid 3i'\). Here \(3\nmid i\), so \(i=i'\). Since \(\SB_j(A)\) has a point exactly when the index divides \(j\) \cite[Proposition~5.1(a)]{KR}, every factor has a point over the smaller field. We need the incidence equations only after reduction.

\hd{Producing witnesses}
Choose the listed rational code, a point \(\xi\) over \(K\) and integer witnesses \(\bb v\) with \(v_h>0\). Take \(z_i=[v_i]D\). The incidence terms now vanish identically. Replace \(D\) temporarily by a free point \(Z\) on \(J\). Both \(\Psi\) and \(\sigma([v_h]Z,Z)\) descend to \(\Q(x)\), \(x=x(Z)\). Indeed \(H\) is even, \(U_1\) is odd, and the fourth power of the homogeneous expression is even.

We verify boundedness on the entire real projective \(x\)-line. Above a finite real \(x\), either complex lift is fixed or negated by conjugation. Each multiple is therefore \(O_J\) or has real \(x\)-coordinate. The functions at the multiples are regular and \(H(Z)>0\), so neither expression has a pole, even if the lift is nonreal. At infinity the ratios of the \(H\)'s are regular. Since \(P(s,\bb c,\bb v)=0\), the tangent calculation gives order at least \(k+1\) for \(L\) at \(O_J\). This removes the remaining possible pole of \(\Psi\). By \eqref{eq:signlimit} the sign term has strictly positive value at infinity.

On a closed neighborhood of infinity, \(\sigma\) is bounded below by a positive constant. On the compact complement of its interior, \(H\) is bounded below by a positive constant. The function \(\Lambda_s\) is bounded on this line. Hence for all sufficiently large available \(M\),
\[
                M\sigma+M^2H>\sqrt{2}\,|\Lambda_s|
                   \qquad\text{on }\PP^1(\R).
\]
The absolute value also covers nonreal lifts, where we need no sign assumption on the individual summands. Lemma~\ref{l:four-squares} gives four squares for \(\Theta^2-2\Lambda_s^2\) in \(\Q(x)\). Pull them back along \(x(D)\). Their sum is nonzero, as required.
\end{proof}

\begin{example}[Why \(\Theta\) contains a quadratic term]\label{ex:sign}
Take \(v_h=2\). At the origin, \(\sigma([2]Z,Z)\) has value \(2/17\). At \(x=0\), the two complex lifts satisfy \(y^2=-432\). The horizontal tangent gives \([2]Z=-Z\). Then \(H(Z)=1\) and \(\sigma([2]Z,Z)=-432^2/2\). A positive integer therefore does not make the linear term positive everywhere on the real \(x\)-line. The term \(M^2H\) corrects this problem without changing the residue at the origin.
\end{example}

\begin{example}[The multiplication test]\label{ex:prod}
For the relation \(v_1v_2=v_3\), take \(k=2\). The numerator before taking its fourth power in \eqref{eq:psi} is
\[
   U_1([v_1]D)U_1([v_2]D)-U_1(D)U_1([v_3]D).
\]
In the parameter \(U_1(D)\) its quadratic coefficient is \(v_1v_2-v_3\). A nonzero coefficient gives a pole of order four after taking the fourth power and dividing by \(H(D)^3\). If the coefficient vanishes, the resulting quotient is regular.
\end{example}

\section{A projective family retaining the witnesses}\label{sec:geometry}

\subsection{Projective coordinates and a smooth open}

The variables just used must have a projective ambient space. Otherwise a resolution could introduce new points at infinity. Use
\[
 G=J^h\times J_0\times\PP^N\times
   \PP_{\PP^r}\big(\OO\oplus\OO(2e)^{\oplus4}\big),\qquad
 g=\dim G=h+5+r+N=16+2r+N .
\]
Use lines in the last bundle. Write \(C=[C_0:\cdots:C_r]\) for its base and \([w_0:\cdots:w_4]\) in the fiber. Rescaling \(C\) by \(\lambda\) rescales the last four coordinates by \(\lambda^{2e}\), up to common fiber scaling. Put \(A_s=\Theta^2-2\Lambda_s^2\) and let \(\widetilde A_s\) be its homogenization of degree \(4e\) in \(C\).
On \(T\times G\) use the rational function
\begin{equation}\label{eq:Xi}
 \Xi_s=\frac{w_0^2\widetilde A_s-\sum_{\nu=1}^4 w_\nu^2}
                {w_0^2(\sum_{j=0}^r C_j^2)^{2e}+\sum_{\nu=1}^4 w_\nu^2}.
\end{equation}
Both forms have weights \((4e,2)\) for base and fiber scaling. At any \(K\)-point with \(K\) as in \eqref{eq:K}, all coefficients are regular by Section~\ref{sec:integer}, including \(1/H(D)\) because \(p\) is nonconstant. The denominator is nonzero by formal reality. If \(r>0\), the choice of \(e\) gives \(\deg_{\bb c}\Psi<2e\). At \(C_0=0\) we therefore have \(\widetilde A_s=-2(\sum_{j>0}C_j^2)^{2e}\). Thus \(\Xi_s=0\) forces \(C_0w_0\ne0\), and in the charts \(C_0=w_0=1\) it is exactly \eqref{eq:test}.

We first work over \(k_0=\Q(T)(s)\), with \(p\) the generic point of \(T\). Inside \(G_{k_0}\) let \(\mH\) be the locus
\begin{equation}\label{eq:open}
  C_0=w_0=1,\qquad \sum_{\nu=1}^4 w_\nu^2=A_s\ne0
\end{equation}
where all the preceding formulas are defined, including the nonvanishing denominator in \eqref{eq:Xi}. It is smooth and geometrically integral of dimension \(g-1\). Indeed it is a smooth family of geometrically integral affine quadrics of dimension three over a nonempty open in \(J^h\times J_0\times\PP^N\times\A^r\). The denominator on this locus is \((1+\sum c_j^2)^{2e}+A_s\). Both this expression and \(A_s\) are quartic in the nonconstant \(M(W)\), with leading coefficient \(H(D)^2\ne0\), so their nonvanishing loci meet. The same reasoning works at any rational \(s\) over \(\Q(T)\). Proposition~\ref{p:test} puts the required positive witnesses in this smooth open. A rational map out of \(\mH\) to a proper variety will therefore suffice.

\subsection{Three conditions on one elliptic curve}

Use \(E:y^2=X^3-X\) with origin \(O\) and points \(e_0,e_+,e_-\) above \(X=0,1,-1\), respectively. These are all its rational points by Fermat's right triangle theorem \cite[Theorem~2.1]{Conrad}. Indeed a point with \(y\ne0\) would give a rational right triangle with legs \(|(X^2-1)/y|\) and \(|2X/y|\), of area one. Moreover \(E(K)=E(\Q)\) for \(K\) as in \eqref{eq:K}. The geometric endomorphism algebras of \(E\) and the Jacobians of the \(T_i\) are the distinct imaginary quadratic fields of discriminants \(-4\) and \(-3\), since the \(j\)-invariants are \(1728\) and \(0\) \cite{Silverman}. Thus the factorization in Section~\ref{sec:fields} excludes nonconstant maps.

Set \(L_2=\Q(\sqrt2)\) and \(I_*=P_*\sqcup\Spec L_2\). Embed \(R,P_*,\Spec L_2\) into pairwise disjoint linear subspaces of \(\PP^A\), with \(A\) as large as needed, and use the point \([1:\sqrt2]\) in its coordinate line. For \(I=R,I_*\) take equations \(f_{Ij}\) cutting out \(I\) of common degree \(l_I\), multiplying by all monomials of the necessary degrees. Put
\[
       H_I(z)=\frac{\sum_j f_{Ij}(z)^2}{(\sum_{\mu=0}^A z_\mu^2)^{l_I}} .
\]
Over formally real fields the zeros are exactly the points of \(I\). On \(E\times\PP^A\times G\) over \(k_0\) form
\begin{equation}\label{eq:rho}
 \rho=\frac{X^2-1}{X^3}H_R(z)
       +\frac{X}{X^2-1}H_{I_*}(z)
       +X(X^2-1)\Xi_s .
\end{equation}
Retain \([l_0:l_1]=[1:\rho]\) as a projective coordinate and impose the conic in \([v_0:v_1:v_2]\)
\begin{equation}\label{eq:conic}
 (l_0^2+l_1^2)(v_0^2+v_1^2)=(l_0^2-l_1^2)v_2^2.
\end{equation}
At \(\rho=0\) the conic is smooth with the point \([1:0:1]\). At \(\rho=\infty\) it has no point over a formally real field.

Start on the open where all expressions are defined, the four marked points of \(E\) are avoided and the conic is smooth. This open in the base is nonempty, since \(\rho\) has a pole at \(e_0\) for general \(z\) and general \(G\)-coordinate. The conic family over it is smooth and geometrically integral. Take its projective graph closure, keeping every coordinate, and a projective resolution \(V_0\) isomorphic over this open \cite{Resolution}. Its dimension is \(A+g+2\).

\begin{center}
\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Mark &\multicolumn{3}{c}{Orders of the three coefficients in \eqref{eq:rho}} & Forced zero\\
\cmidrule(lr){2-4}
& first & second & third &\\
\midrule
\(e_0\)&\(-6\)&\(2\)&\(2\)& \(H_R\)\\
\(e_+,e_-\)&\(2\)&\(-2\)&\(2\)& \(H_{I_*}\)\\
\(O\)&\(2\)&\(2\)&\(-6\)& \(\Xi_s\)\\
\bottomrule
\end{tabular}
\end{center}
The orders follow from the double cover \(X:E\to\PP^1\), ramified at the four marks. Write \(\rho=\sum_i a_i H_i\) for the three terms in \eqref{eq:rho}, with \(H_3=\Xi_s\). Where \(\rho\) is finite and all \(H_i\) are regular, use the identity
\begin{equation}\label{eq:divided}
     a_i^{-1}\rho=H_i+\sum_{j\ne i}(a_j/a_i)H_j
\end{equation}
near a mark at which \(a_i\) has a pole. This identity holds on the resolution by density. Both \(a_i^{-1}\) and the ratios vanish at the mark, so the indicated \(H_i\) vanishes even on the exceptional locus.

\begin{lemma}[Four retained loci]\label{l:four}
Fix \(z_0\in\PP^A(\Q)\) outside \(R\cup I_*\). Over \(k_0\), \(V_0\) receives rational maps from \(R,P_*,\Spec L_2,\mH\), with the constant objects base changed to \(k_0\). Their image closures are disjoint and have dimensions \(d,2,0,g-1\), respectively. The first three maps recover the given embeddings by projection to \(\PP^A\). The last has \(z=z_0\) and recovers the witness point by projection to \(G\).
\end{lemma}
\begin{proof}
At the generic points of the first three sources fix \(z\) at the indicated embedding. Use the origins in the elliptic factors of \(G\), zero affine coordinates and a coordinate point of \(\PP^N\). All needed denominators are nonzero. In particular the sum of squares defining \(H_I\)'s denominator is nonzero at the two generic points by formal reality, and at the quadratic point by \(1+2\ne0\). Take a formal parameter on \(E\) at \(e_0\) for \(R\) and at \(e_+\) for the other two. For the fourth source put \(z=z_0\), use the generic witness and take a parameter at \(O\).

In each case keep all coordinates except the elliptic mark and the graph and conic coordinates fixed along the arc. The coefficient with a pole multiplies zero identically. Both other terms vanish at the mark. Thus \(\rho\) extends with value zero. Smoothness lifts \([1:0:1]\) to the conic over the complete power series ring. The punctured arc lies in the original smooth open, so properness extends it to \(V_0\). Its special point gives the asserted map over the function field of each source. The retained projections prove the dimension and disjointness assertions.
\end{proof}

\subsection{Cutting to dimension and spreading over the line}

\begin{lemma}\label{l:cut}
If \(d\ge g-1\), there is a smooth projective geometrically integral \((d+1)\)-fold over \(k_0\) mapping to \(V_0\), with lifts of all four rational maps of Lemma~\ref{l:four}.
\end{lemma}
\begin{proof}
Write \(N_0=\dim V_0\), \(c'=N_0-d-1\), and let \(C\) be the reduced union of the four image closures. Choose the ambient \(\PP^A\) large enough that \(c'>0\). In a projective embedding choose hypersurfaces successively through \(C\). For sufficiently high degree the twisted ideal is globally generated. Increasing the degree by one makes the system give an immersion off \(C\), as one sees by multiplying each generator by all the linear coordinates.

At one smooth point of each geometric component of \(C\), away from the other components, the differentials span the conormal space. For a component of dimension \(j\) this space has dimension \(N_0-j\ge c'+1\). At each step require the new differential to be independent of all previous ones there. These finitely many nonempty open conditions can be imposed together with Bertini over the infinite field \(k_0\). Indeed the successive intersections off \(C\) are smooth and geometrically integral by Bertini \cite{Stacks}, applying hyperplane irreducibility to the projective closure of the immersed open, of dimension at least two before each cut.

After \(c'\) cuts every component has dimension at least \(d+1\), whereas \(\dim C\le d\). No component can be supported on \(C\). The reduced intersection is thus geometrically integral, and independence of differentials gives smoothness at every prescribed generic point. Resolving projectively while preserving the smooth locus lifts all four rational maps. This also works when \(d=g-1\).
\end{proof}

\begin{proposition}\label{p:spread}
Over a nonempty open of the \(s\)-line there is a smooth projective family of geometrically integral \((d+2)\)-folds \(Z_s/\Q\) with morphisms to \(T,E,\PP^A\). At each rational parameter the following properties hold.
\begin{enumerate}
\item There are rational maps to \(Z_s\) over \(T\) from \(T\times R,\ T\times P_*,\ T_{L_2}\) with marks \(e_0,e_+,e_+\), respectively. The generic fiber over \(T\) is smooth and geometrically integral.
\item If a product in \(\mW_s\) has a point over \(K\) in \eqref{eq:K}, there is a \(K\)-point of \(Z_s\) with \(T\)-coordinate the natural projection.
\item For an arbitrary \(K\)-point of \(Z_s\), mark \(e_0\) forces \(z\in R(K)\), either \(e_+\) or \(e_-\) forces \(z\in P_*(K)\), and \(O\) forces a product on the list to have a point over \(\Q(B'_\epsilon\times V)\).
\end{enumerate}
\end{proposition}
\begin{proof}
Spread the variety of Lemma~\ref{l:cut} over a nonempty open of \(T_{\Q(s)}\), retaining smoothness, projectivity, geometric integrality of fibers and all coordinate maps. Take the graph closure over the entire curve and resolve projectively off the smooth open. The total space over \(\Q(s)\) is geometrically integral since the base and generic fiber are. It has dimension \(d+2\).

Spread out the total space and its morphisms over an open of the parameter line. Retain the coordinates in \(G\), the graph coordinate \([l_0:l_1]\) and the conic coordinates as well as \(T,E,\PP^A\). Shrink so that the projective family is smooth with geometrically integral fibers. On a nonempty open of \(T\times\A^1\) spread out the original smooth family, its identification with the restriction of the total space and all four rational maps. Here we use finite presentation and openness of geometric integrality in smooth proper families \cite{Spread}.

For \(R,P_*\) and the explicit open \(\mH\) of \eqref{eq:open}, the sources are smooth over the base open with geometrically integral fibers. The domains of the maps have open images in the base. Restrict to their intersection. For the constant quadratic source remove the image of the closed complement of its domain under the finite projection. This retains the generic point of the base. The maps now have dense domains on every fiber, with the indicated projection identities. The projection of this common open to the \(s\)-line is open. Restricting to its image keeps the generic point of \(T\) in every remaining slice.

The equations \eqref{eq:conic} and \eqref{eq:divided} have a different role. They hold on the resolution by density and restrict to the cut wherever regular. On the corresponding charts of the integral total space they again hold by density. Hence they hold after specialization even at exceptional points, independently of the domains of the four maps.

This proves (i). In (ii) the natural projection embeds \(\Q(T)\) in \(K\). Proposition~\ref{p:test} gives a point of the specialized smooth \(\mH\) over \(K\). Apply Lang--Nishimura to its rational map into the proper generic fiber over \(T\), after extending scalars to \(K\). This works even if the given witness is outside the domain of that rational map.

For (iii), a \(K\)-point must map to the generic point of \(T\), since \(K/\Q\) is regular and \(T(\Q)=\varnothing\). In particular the extra closed fibers introduced in taking the model cannot affect the argument. The \(E\)-coordinate is one of the four marks, \eqref{eq:conic} forces \(\rho\) to be finite, and the three functions multiplied by the coefficients in \eqref{eq:rho} are regular at the tested point. Apply the table and Proposition~\ref{p:test}, now for the actual \(T\)-coordinate. Regularity of \(K/\Q\) excludes \(\Spec L_2\).
\end{proof}

\section{Proof of the theorems}\label{sec:end}

Keep the coding format fixed and take \(n-a\ge g=16+2r+N\). Then
\[
       d=n-a-1\ge g-1,\qquad
       Y_s=Z_s\times B'_0,\qquad B=T\times B'_0.
\]
By Proposition~\ref{p:spread}, this gives a smooth projective family of geometrically integral varieties of dimension \(d+2+(a-1)=n\) with a morphism to \(B\). The generic fiber over \(B\) is the generic fiber over \(T\) of \(Z_s\), extended to \(\Q(B)\). For \(\mX=\{1\}\) we have \(h=11\), \(G=J^{11}\times J_0\times\PP^4\) and \(g=16\). In particular the same construction with just this class proves the asserted bound for Theorem~\ref{t:main}.

\subsection{The common arithmetic data}
The maps from \(T\times P_*\) and \(T_{L_2}\) give rational maps to \(Y_s\) over \(B\) from \(B\times P_*\) and \(B_{L_2}\). The first yields a rational section over \(L_0\), since \(P_*(L_0)\ne\varnothing\). More explicitly, apply Lang--Nishimura over \(L_0(B)\) to the map from the smooth surface \(P_*\) to the proper generic fiber. The extension degrees are three and two. Lemma~\ref{l:invariants} therefore proves all the base-change equalities, and \(\ind B=3\) gives \(\ind Y_s=3\).

Over a number field or an extension of a completion, a \(B\)-point gives a \(P_*\)-point by Lemma~\ref{lem:base}. Lang--Nishimura applied to \(B\times P_*\rat Y_s\) gives a \(Y_s\)-point. The reverse implication is projection. On algebraic extensions the result follows by finite definition of points.

\subsection{The exact point condition}
For \(X'\in\mX\) we claim
\begin{equation}\label{eq:list}
 Y_s\big(\Q(B\times X')\big)\ne\varnothing
 \quad\Longleftrightarrow\quad
            \exists\,X\in\mW_s\quad X\preceq X'.
\end{equation}
Write \(K=\Q(B\times X')\). The classes \(\beta,\alpha_1,\ldots,\alpha_m\) survive over \(\Q(B)\) by Section~\ref{sec:fields}. They remain nonzero over \(K\). Indeed \(X'\) acquires a point over an extension of \(\Q(B)\) of degree prime to three, by taking successive maximal subfields of the division representatives of its factors. If a class of order three split over \(K\), Lang--Nishimura applied to the rational map from \(X'\) to its Severi--Brauer variety would split it over this finite extension, contradicting restriction and corestriction. Thus \(R(K)=P_*(K)=\varnothing\).

By Proposition~\ref{p:spread}(iii), a \(Y_s\)-point forces the mark \(O\) and a listed \(X\) with a point over \(\Q(B'_0\times X')\). Over \(\Q(X')\), the product \(B'_0\) has a point after adjoining \(L_0\). Lang--Nishimura gives an \(X\)-point over that cubic extension, and the index argument in Proposition~\ref{p:test} gives the existence of a point over \(\Q(X')\). Conversely a listed \(X\) with \(X\preceq X'\) has a \(K\)-point. Use Proposition~\ref{p:spread}(ii) and the natural \(B'_0\)-coordinate. This proves \eqref{eq:list}.

\subsection{Why there is no intermediate dimension}
For \(X'=1\), the right side of \eqref{eq:list} means that some listed product has a rational point. In this case the construction of the point uses the natural coordinates of \(B\), so it gives a rational section. Projection and Lang--Nishimura give \(P_{Y_s}=P_B\). Lemmas~\ref{l:min} and~\ref{lem:base} imply \(d(Y_s)=\cdim Y_s=a\).

Suppose no listed product has a rational point. None has a point over either
\[
                    F=\Q(B\times R),\qquad F_*=\Q(B\times P_*).
\]
Otherwise a rational map from the corresponding smooth product to the listed product, followed by Lang--Nishimura over a number field of degree a power of three as in Lemma~\ref{lem:fields}, would give a point over that number field. The index of every factor is prime to three, so the product has a rational point over \(\Q\). This contradiction rules out \(O\) over both fields. Lemma~\ref{lem:fields} and Proposition~\ref{p:spread} now give the following information.
\[
\begin{array}{@{}lccc@{}}
 \toprule
 \text{Field} &\text{Source of a point}&\text{Possible marks}&\text{Required }z\\
 \midrule
 F & B\times R & e_0 & z\in R(F)\\
 F_* & B\times P_* & e_+,e_- & z\in P_*(F_*)\\
 \bottomrule
\end{array}
\]
For \(\Q\subseteq L\subseteq F\), a point over \(L\) yields points of both \(B\) and \(R\) over \(L\) itself. Indeed the \(z\)-projection is defined over \(\Q\) and the equations of \(R\) vanish after extension to \(F\). Lemma~\ref{lem:fields} gives
\[
                    \trdeg_{\Q} L\ge a+d=n-1 .
\]
The two rows have disjoint marks. Lemma~\ref{lem:two} therefore gives \(\cdim Y_s=n\), and Lemma~\ref{l:min} gives \(d(Y_s)=n\).

\subsection{Choosing a parameter and deciding compression}
Choose a repeated index \(j\) of a program enumerating \(\mA\) for which \(\lambda_j(\Q)\) avoids the finite excluded set. By Lemma~\ref{l:cubic}, the list at \(\lambda_j(x)\) consists precisely of the products listed on input \(x\). Taking its upward closure leaves that row unchanged. Now \eqref{eq:list} proves \eqref{eq:joint}, and its specialization at \(1\) gives \eqref{eq:gap}. Taking the class \(\{1\}\) gives arbitrary c.e.\ sets with the absolute bound \(16\). Proposition~\ref{p:degree} proves optimality of the degree. This finishes Theorems~\ref{t:main} and~\ref{t:sim}.

\begin{proof}[Proof of Corollary~\ref{c:dec}]
Use \eqref{eq:gap} with a c.e.-complete set. All the positive tests are equivalent to the small case by Theorem~\ref{t:main}. They are enumerable by searching for a rational section on affine charts and checking identities of rational functions in \(\Q(B)\). In particular a rational map from \(B\) to \(Y_s\) need not itself be a section, but its existence implies that some section exists in this family. For a two-sided approximation factor \(C\ge1\), take \(a=1\) and fix \(n\ge17\) with \(n>C^2\). The allowed intervals \([1/C,C]\) and \([n/C,Cn]\) are disjoint. This would decide the small case.
\end{proof}

The reductions use fixed finite rational data. Once the open \(U\) is fixed, a rational cube test decides whether a given excluded value belongs to a given cubic image. The class \(\beta\) was specified by two local invariants. The construction bounds the dimension but gives no practical bound on the degrees of the defining equations.

\begin{example}[Different point predicates with the same dimension]\label{ex:conics}
Allow the empty product and single real-soluble conics. For any fixed nonsplit such conic \(C\), use a constant row equal to its upward closure. Since the row omits \(1\), the resulting fiber is incompressible. On the nonsplit conics its answers to \eqref{eq:joint} single out precisely the isomorphism class of \(C\), by Amitsur's theorem. Infinitely many choices exist by taking quaternion algebras ramified at distinct pairs of finite primes. The resulting fibers of the same family are pairwise not stably birational. Indeed a stable birational equivalence between smooth projective varieties preserves the full point predicate by Lang--Nishimura in both directions.
\end{example}

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}